\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.75cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Essential uniqueness of weak parametrizations of metric spheres},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title{Essential uniqueness of weak parametrizations of metric spheres}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
     \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
     \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\Sph}{\mathbb S^2}
\newcommand{\Lip}{\operatorname{Lip}}
\begin{document}
\begin{abstract}
A finite-area metric two-sphere is reciprocal if and only if its weakly quasiconformal parametrizations are unique up to quasiconformal change of parameter. It suffices to compare parametrizations of weak distortion \(4/\pi\). On every such sphere, even without uniqueness, one can choose a single parametrization that detects prescribed crossing moduli on a countable disjoint family of closed quadrilaterals.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
Classical conformal uniformization identifies a smooth Riemannian two-sphere with the Riemann sphere. For general metric surfaces, the behavior of crossing moduli becomes decisive. The quasisymmetric uniformization of Ahlfors regular, linearly locally contractible metric spheres by Bonk and Kleiner \cite{BK} is a foundational result in this direction. Rajala \cite{Rajala} characterized quasiconformal uniformizability through reciprocity, expressed in terms of conjugate families of curves in quadrilaterals. The weak uniformization theorem of Ntalampekos and Romney \cite{NR} supplies a one-sided modulus inequality even on finite-area metric spheres without a length-metric assumption.

The weak theorem permits cellular fibers, and therefore raises a question of rigidity rather than existence. Ntalampekos \cite[Problem 6.13]{survey} asks whether essential uniqueness of all weak parametrizations forces reciprocity. A related problem of Creutz and Romney \cite[Question 1.6]{CR} concerns energy-minimizing parametrizations of disks. We resolve the sphere question for the full weak class, with no energy-minimality hypothesis, and establish an auxiliary construction that detects prescribed crossing moduli.
Let \(X\) be a metric space homeomorphic to the two-sphere with finite normalized Hausdorff measure \(m=\mathcal H^2\). For a curve family \(\Gamma\), \(\Mod\Gamma\) is the quadratic modulus, namely the infimum of \(\int \rho^2\,dm\) over nonnegative Borel densities whose integral on every rectifiable member is at least one. A weak \(K\)-parametrization is a continuous proper cellular surjection \(F:\Sph\to X\) satisfying \(\Mod\Lambda\le K\Mod(F\Lambda)\) for every curve family \(\Lambda\). On a sphere cellular fibers are compact connected nonseparating sets. Denote the constant \(4/\pi\) by \(K_*\).
\begin{theorem}\label{thm:main}
The following conditions are equivalent:
\begin{enumerate}
\item \(X\) is reciprocal.
\item Any two weak parametrizations agree after quasiconformal reparametrization of the source.
\item The same assertion holds for weak \(K_*\)-parametrizations.
\end{enumerate}
\end{theorem}
On a reciprocal target every weak parametrization is already a quasiconformal homeomorphism \cite[Lemma 6.9]{survey}, giving \((1)\Rightarrow(2)\); inclusion of the test class gives \((2)\Rightarrow(3)\). A quasiconformal change of parameter reduces any weak parametrization to the constant \(K_*\) by \cite[Theorem 6.1]{NR} and uniformization of the resulting Riemann sphere, so \((3)\Rightarrow(2)\).

For the remaining implication, Section~\ref{sec:detect} constructs a weak parametrization detecting the crossing modulus of a given quadrilateral. Ordered samples of rectifiable arcs are used to insert Riemannian ribbons, after which normalized parametrizations of the enlarged spheres converge to a parametrization of the original target. Section~\ref{sec:rigidity} proves that essential uniqueness excludes collapsed fibers and vanishing weak upper gradients, and bounds the distortion of all changes of parameter. Combining the two results proves reciprocity.

\section{A parametrization adapted to a quadrilateral}\label{sec:detect}
Write \(Q\subset X\) for a closed Jordan quadrilateral, \(A,C\) for opposite sides, \(\Gamma\) for paths in \(Q\) joining those sides, and \(M=\Mod_X\Gamma\). For a continuous map \(F\), write \(F^{-1}\Gamma=\{\beta:F\circ\beta\in\Gamma\}\) for the full inverse family of paths.
\begin{theorem}\label{thm:detect}
For every \(\tau>0\) there exists a weak \(K_*(1+\tau)\)-parametrization \(F\) such that
\begin{equation}\label{eq:detect}
 \Mod_{\Sph}\{\beta:F\circ\beta\in\Gamma\}\ \ge\ \tau M/K_* .
\end{equation}
\end{theorem}
If \(M=0\), use the existence theorem \cite[Theorem 6.1]{survey}. Henceforth \(M>0\); it is finite because \(\delta_0=\operatorname{dist}(A,C)>0\).

The proof proceeds by sampling and ordering arcs (Lemma~\ref{lem:sample}), inserting ribbons (Lemma~\ref{lem:ribbon}), and taking a normalized limit.

\subsection{Sampling and sorting arcs}
\begin{lemma}\label{lem:sample}
There exist positive continuous functions \(q_n\) on \(X\) and finite ordered lists of rectifiable crossing arcs \(\alpha_i\) (coincidences are allowed), whose length measures \(\sigma_i\) and averages \(\nu_n=N^{-1}\sum_{i=1}^N\sigma_i\) satisfy
\begin{equation}\label{eq:sample}
 \int q_n\,d\nu_n\le M_n^{-1}+o(1),\qquad
 \limsup_n\int\phi/q_n\,d\nu_n\le\int\phi\,dm
 \quad(0\le\phi\in C(X)).
\end{equation}
Here \(M_n\uparrow M>0\).
\end{lemma}
\begin{proof}
Let \(M_n\) be the modulus restricted to lengths at most \(L_n\uparrow\infty\). Adding the constant \(1/L_n\) to an admissible density shows \(M_n\uparrow M\). Ignore any initial zero terms. Consider compact pairs \((\gamma,c)\) with \(\gamma:[0,1]\to Q\) joining the two sides and \(\delta_0\le c\le L_n,\ \Lip\gamma\le c\). Some probability average of \(c\gamma_*dt\) equals \(g_n m\), with \(\|g_n\|_2\le M_n^{-1/2}\). To prove this, observe that their averages form a weak-star compact convex set of positive measures by compactness of the path-speed parameter space. The nonnegative \(L^2\)-ball of radius \(M_n^{-1/2}\), regarded as densities of measures, is weak-star compact as well. If they were disjoint, a continuous test function would strictly separate them. Replacing the separator by its positive part does not increase the supremum on the ball, and cannot decrease the infimum over paths. Normalize by the latter to get a continuous admissible density of squared norm \(<M_n\), testing rectifiable curves at constant speed. This contradicts the definition.
Choose \(b_n\ge0\) continuous with \(\|b_n-g_n\|_2\le n^{-3}\), and put \(q_n=b_n+n^{-1}\). Then \(\int q_ng_n\,dm\le M_n^{-1}+o(1)\) and \(g_n/q_n\le1+n|b_n-g_n|\). Choose a dense sequence \(\phi_j\) in the positive unit ball of \(C(X)\), beginning with 1. Approximate the average on \(q_n,\phi_1/q_n,\ldots,\phi_n/q_n\) by finitely many equal-weight samples within \(1/n\); finite atomic probability approximations and rationalization of the weights give such samples. Each trajectory contains a shortest arc in its trace between its endpoints by constant-speed compactness. Delete loops and retain only the portion between the last visit to \(A\) before its first visit to \(C\) and this visit to \(C\). The arc's length measure is dominated by \(c\gamma_*dt\) by the length formula.

These arcs can be sorted from bottom to top without increasing their pointwise multiplicity. In topological rectangle coordinates extend their ends to common left and right vertices by straight segments in two outer strips. For two extended arcs \(\alpha,\beta\), each component of \(\beta\) strictly below \(\alpha\) cuts off a subdisc bounded by this excursion and an interval of \(\alpha\). The intervals are nested or disjoint inside: interlaced endpoints force crossings in a Jordan disc. Each nontrivial interval lies in a maximal one: the endpoints of any larger interval stay a positive distance apart by compact embeddedness, so uniform continuity of \(\beta\) allows only finitely many disjoint excursions giving such intervals. Replace the maximal intervals by their excursions. They have disjoint interiors, and their diameters tend to zero in any infinite sequence, so the result is an embedded arc. Its lower component is below both original arcs; smaller excursions are cut off inside the removed discs. Any common lower bound is below the new arc by separation. Reflection constructs the least upper bound. These two envelopes are contained in the original union and can meet only where both originals met; hence the summed indicators decrease pointwise. Repeatedly extract the greatest common lower bound, retaining each upper output for the next sweep. This sorts finitely many arcs, including coincident subarcs. Each envelope uses an entire outer tail on each side because there is no interior branching of the tails; delete these tails. The length measures of the sorted arcs retain the two estimates from the sampled curves because their summed length measures have not increased. The second estimate in \eqref{eq:sample} follows first for the dense tests and then by uniform approximation, using the mass bound from the first test \(1\).
\end{proof}

\subsection{Inserting bands without assuming a length metric}
\begin{lemma}\label{lem:ribbon}
For the lists in Lemma~\ref{lem:sample}, there are finite-area metric spheres \(Y_n\) and monotone \(1\)-Lipschitz projections \(\pi_n:Y_n\to X\), obtained by inserting ribbons along the ordered arcs, with \(m_n=\mathcal H^2_{Y_n}\) satisfying
\begin{equation}\label{eq:measure}
 \limsup_n\int\phi\circ\pi_n\,dm_n\le(1+\tau)\int\phi\,dm\quad(0\le\phi\in C(X)).
\end{equation}
There are crossing families \(\mathcal L_n\) in disjoint truncated ribbon interiors with \(\liminf_n\Mod\mathcal L_n\ge\tau M\). Their projected curves lie in \(Q\), with endpoints at distances tending to zero from the corresponding designated sides.
\end{lemma}
\begin{proof}
Cut the surface along an arc \(\alpha:[0,l]\to X\) parametrized by length. First complete its complement in the infimum-of-connected-diameters distance \(d_c\). Uniform conjugacy to a planar slit shows the result is a closed disc: for a straight slit the map \(z\mapsto(z+z^{-1})/2\) on the exterior circle gives the compactification, and the two banks of an interior slit point cannot be joined inside a small neighborhood. The topological conjugacies and their inverses preserve uniform smallness of diameters on compact sets. Let \(\pi\) denote the projection. To keep the original metric locally off the slit, allow a chain step from \(u\) to \(v\) at cost \(d_X(\pi(u),\pi(v))\) whenever \(d_c(u,v)\) is at most half the smaller projected distance to the slit; otherwise use cost \(d_c(u,v)\). Take the infimum of total costs, first on the complement and then with the completed slit points. Projection stays 1-Lipschitz. To see separation of the two banks over an interior point, choose disjoint closed bank neighborhoods with positive \(d_c\)-distance whose union contains the full preimage of a sufficiently small closed projected ball about that point. A chain of total cost tending to zero stays over arbitrarily small projected balls. Every expensive step then has \(d_c\)-length tending to zero, while by the cheap-step criterion the same is true of each cheap step. Thus no step could pass between the two bank neighborhoods, which rules out such a chain. All other distinct projections stay separated as well. The resulting metric induces the compact slit topology, and away from the slit it is locally the original distance. One-sided lifts of curves in a closed side retain length: projected length is a lower bound, and a subarc on a fixed side has connected diameter at most its length (use one-sided approximation in the slit completion). This gives the upper bound on every partition.

Glue a ribbon with length metric \(ds^2+w(s)^2dt^2,\ 0<t<1\), along its two long banks. Its completion collapses each end to one point for continuous positive interior width tending to zero there. The chain metric on the glued sphere is a metric: projection again bounds the cost below, interior ribbon points have positive distance from the banks, and distinct banks over an interior point cannot be connected by vanishing-cost chains. Indeed near that point the corresponding compact boundary neighborhoods in either piece have positive separation. Both interiors are locally isometric to their original metrics. Each bank is a 1-Lipschitz image of \([0,l]\) in the chain metric: the one-sided subarc from parameter \(s\) to \(s'\) supplies a chain of cost at most \(|s-s'|\). Thus the two banks have total \(\mathcal H^1\)-measure at most \(2l\), hence \(\mathcal H^2\)-measure zero. In the ribbon interior the change of coordinate \(u=\int^s dv/w(v)\) gives the continuous positive conformal factor \(w(s)^2\) multiplying \(du^2+dt^2\). The normalized Hausdorff area is \(w(s)\,ds\,dt\) (by local comparison with the constant conformal factor at each point). Projecting the interior ribbon consequently adds the measure \(w(s)\,ds\) along the arc.

Insert from bottom to top. Remaining arcs lift into the closed upper side with unchanged lengths, even at shared endpoints and coincident segments. Earlier ribbon interiors are consequently undisturbed. Let \(Y_n\) be the resulting sphere and \(\pi_n:Y_n\to X\) its monotone 1-Lipschitz projection. Put \(\epsilon_n\downarrow0,\ \epsilon_n<\delta_0/3\) and choose on ribbon \(i\) the width
\[
 w_i(s)=\frac{\tau}{N q_n(\alpha_i(s))}
 \min\{1,s/\epsilon_n,(l_i-s)/\epsilon_n\}.
\]
The projected area estimate \eqref{eq:measure} follows from \eqref{eq:sample} and the sum of the added measures.

In each ribbon consider the full family of curves in \([\epsilon_n,l_i-\epsilon_n]\times(0,1)\) joining the two vertical sides. Its modulus equals \(1/\int_{\epsilon_n}^{l_i-\epsilon_n} ds/w_i(s)\): the lines of fixed \(t\) give the lower bound by Cauchy--Schwarz, and the constant admissible density in the conformal rectangle of horizontal coordinate \(u\) gives the upper bound for all crossings. Add over the disjoint interiors and apply the harmonic-arithmetic mean inequality. The union \(\mathcal L_n\) has modulus at least \(\tau/\int q_n\,d\nu_n\), with lower limit at least \(\tau M\). Each projection stays in the corresponding arc in \(Q\), with both endpoints within \(\epsilon_n\) of their designated sides. The truncation is needed because inverse widths may be nonintegrable at a collapsed tip.
\end{proof}

\subsection{Normalization and limits}
Choose weak \(K_*\)-parametrizations \(h_n:\Sph\to Y_n\). For each open ribbon interior \(V\), the preimage \(U_n=h_n^{-1}(V)\) is an open connected surface by proper monotonicity. Also \(\Sph\setminus U_n\) is connected, as it is the preimage of the connected closed complement of the ribbon interior. Thus \(U_n\) is simply connected by the planar domain criterion. The restriction to \(U_n\) is a proper cell-like surjection onto \(V\) with the same weak modulus inequality. The ribbon's continuous positive conformal factor in the coordinates \((u,t)\) gives finite upper area density at each interior point (local comparison with a constant factor gives density one when normalized by \(\pi r^2\)). By \cite[Theorem 6.8]{survey} this restriction is a homeomorphism.

Fix \(0<\delta<1/4\). The rectangle \([\epsilon_n,l_i-\epsilon_n]\times[\delta,1-\delta]\) is compactly contained in the ribbon interior. Its inverse image is a closed quadrilateral; modulus duality applies to both quadrilaterals. The weak inequality for the conjugate crossing family and the reciprocal identity for the two moduli imply the reverse inequality \(\Mod(h_n^{-1}\mathcal L_{i,n,\delta})\ge K_*^{-1}\Mod\mathcal L_{i,n,\delta}\) for the full crossing family in this rectangle. Its modulus is \((1-2\delta)/\int_{\epsilon_n}^{l_i-\epsilon_n}ds/w_i(s)\). These inverse families are contained in the full inverse families of \(\mathcal L_n\) and occupy disjoint ribbon preimages. Add their moduli and let \(\delta\downarrow0\) before \(n\to\infty\) to obtain
\begin{equation}\label{eq:reverse}
 \liminf_n\Mod(h_n^{-1}\mathcal L_n)\ \ge\ \tau M/K_* .
\end{equation}
Precompose \(h_n\) with a M\"obius map so that \(F_n=\pi_n h_n\) maps three fixed source points to three fixed distinct target points; use the same notation for the precomposed maps, since modulus is conformally invariant. Write \(dS\) for standard Riemannian area measure of the unit sphere (total area \(4\pi\)). The characterization by weak upper gradients \cite[Theorem 6.18]{survey} supplies \(a_n\) for \(h_n\), also controlling \(F_n\), with
\[
 \int_{\Sph}\phi(F_n)a_n^2\,dS\le K_*\int_{Y_n}(\phi\circ\pi_n)\,dm_n .
\]
Combined with \eqref{eq:measure}, this yields the pushed-forward area bound for the limiting parametrization after the weak-gradient compactness argument below.
On almost every source circle in a small conformal chart the image length is at most the integral of \(a_n\). Cauchy--Schwarz and integration against \(ds/s\), \(r<s<\sqrt r\), give one circle of image length \(\le C/\sqrt{\log(1/r)}\) by uniform boundedness of \(\|a_n\|_2\). Exceptional circles can be omitted by Fubini, using an \(L^2\)-density of infinite integral on the zero-modulus exceptional family. Uniform topological equivalence of \(X\) to the round sphere puts this image in an open disc of uniformly small diameter. Two marked source points lie outside the source circle and at least one of their images lies outside the target disc. The connected preimage of the target disc's closed complement therefore cannot meet the interior of the source circle. Thus \(F_n\) are uniformly equicontinuous.

Pass to \(F_n\to F\) uniformly and \(a_n\rightharpoonup a\) weakly in \(L^2\). The limit is surjective and monotone: for two points of a fiber take inverse images under \(F_n\) of shrinking closed discs around their limiting image containing both images; a Hausdorff limit of these compact connected sets joins the two points in the fiber. The fibers are nonseparating since the preimage of any compact target path avoiding a given point is connected; the complement of its fiber is therefore connected. For tail convex combinations of \(a_n\) converging strongly to \(a\), take a subsequence with summable errors. Outside a family of zero modulus all the endpoint inequalities hold and the convex combinations of the path integrals tend to the integral of \(a\). Uniform convergence of \(F_n\) proves the upper-gradient inequality for \(F\). Apply weak lower semicontinuity to \(\sqrt{\phi(F_n)}a_n\); uniform convergence and \eqref{eq:measure} yield \(F_*(a^2dS)\le K_*(1+\tau)m\), first on continuous tests and then as measures. This gives the asserted weak constant.

Let \(\Lambda=\{\beta:F\circ\beta\in\Gamma\}\), \(B=\Mod\Lambda\). If \(B=\infty\), the desired estimate already holds. For fixed \(L\) the inverse crossings of source length at most \(L\), taken with their constant-speed parameters, lie in a compact space of Lipschitz path-speed pairs. Equicontinuity and \(\delta_0=\operatorname{dist}(A,C)>0\) bound these speeds away from zero for late indices. Each limiting pair \((\beta,c)\) has \(\Lip\beta\le c\), \(\beta\in\Lambda\), because the projected crossings stay in \(Q\) and their endpoint errors vanish. For \(b>B\) there is a nonnegative continuous \(v\) with \(\|v\|_2^2<b\) and \(c\int_0^1v(\beta(t))dt>1\) on these limiting pairs. In fact the convex compact set of averages of \(c\beta_*dt\) misses the \(L^2\)-ball of positive densities of radius \(1/\sqrt b\): an intersection would force every density admissible for \(\Lambda\) to have norm at least \(\sqrt b\). If the limiting set is empty there are no late inverse crossings of the bounded lengths under consideration, and we take \(v=0\). Otherwise separation and rescaling as in Lemma~\ref{lem:sample} give the stated test function. By compactness \(v\) is admissible on all late crossings of length at most \(L\); add \(1/L\) for longer crossings. Hence the upper limit of the square roots of the inverse-crossing moduli is at most \(\sqrt b+\sqrt{4\pi}/L\). Let \(L\to\infty,\ b\downarrow B\) and use \eqref{eq:reverse}, proving Theorem~\ref{thm:detect}.

\begin{corollary}\label{cor:disjoint}
For countably many pairwise disjoint closed quadrilaterals, each with a designated pair of opposite sides, a single weak \(K_*(1+\tau)\)-parametrization satisfies \eqref{eq:detect} on each.
\end{corollary}
\begin{proof}
Use the first \(n\) positive-modulus quadrilaterals at stage \(n\). Use the area restricted to each quadrilateral for its sampling and make the errors on the finite set of area tests at most \(n^{-2}\) each, the errors on the modulus tests at most \(n^{-1}\). Make the end truncations shorter than \(1/n\). Finitely many disjoint closed quadrilaterals have disjoint neighborhoods, so no slit changes another quadrilateral's lengths. The sum of the area main terms is bounded by the integral on \(X\), and the total error is at most \(\tau/n\). Take the one normalized convergent subsequence above. Each fixed quadrilateral appears at all sufficiently late indices and the limiting argument applies to it.
\end{proof}

\begin{remark}
The pairwise disjointness of the closed quadrilaterals permits the slit insertions for each finite collection to occur in disjoint neighborhoods; this preserves the estimates for each separate crossing family.
\end{remark}

\section{Rigidity of the change of parameter}\label{sec:rigidity}
\begin{lemma}[Absence of nondegenerate fibers]\label{lem:homeo}
Under essential uniqueness as in Theorem~\ref{thm:main}(2), every weak parametrization is a homeomorphism.
\end{lemma}
\begin{proof}
Let \(H\) be a weak parametrization. If it is not a homeomorphism, a nondegenerate fiber \(E=H^{-1}(p)\) is cellular, and its complement, like that of a closed segment or disc \(D\), is simply connected and conformally equivalent to the open disc. Take a conformal equivalence from the complement of \(D\) to that of \(E\), compose with \(H\), and extend by \(p\) on \(D\). Continuity follows since at points tending to \(D\) all cluster images under the equivalence are in \(E\). The fibers are connected and nonseparating. Pull the weak upper gradient conformally to \(\Sph\setminus D\) and extend it by zero on \(D\); its pushed-forward energy does not increase. Write \(\widetilde H\) for the replacement map and \(\widetilde a\) for this gradient. The exceptional families in the complement, extended to curves containing any of their exceptional subcurves, still have zero modulus: an auxiliary \(L^2\) density with infinite integral on the exceptional family can be extended by zero to the sphere. Hence the inequalities hold on all compact subintervals in the complement outside a zero-modulus family. If a remaining rectifiable curve \(\gamma:[0,1]\to\Sph\) meets \(D\), let \(t_1=\min\gamma^{-1}(D)\) and \(t_2=\max\gamma^{-1}(D)\). By continuity at the visit times and constancy on \(D\),
\[
 d_X(\widetilde H(\gamma(0)),\widetilde H(\gamma(1)))
 \le d_X(\widetilde H(\gamma(0)),p)+d_X(p,\widetilde H(\gamma(1)))
 \le \int_\gamma\widetilde a\,ds .
\]
Here the two terms are bounded by integrals over the portions before \(t_1\) and after \(t_2\), using compact subintervals and then continuity; an empty portion contributes zero. Curves avoiding \(D\) already satisfy the inequality on the complement. Thus both replacements remain weak parametrizations. They cannot differ by a source homeomorphism since the replacement fiber over \(p\) is a disk in one case and a segment in the other.
\end{proof}

\begin{lemma}[Positivity of the weak upper gradient]\label{lem:positive}
Under essential uniqueness, if \(H_*(a^2dS)\le K m\) for a weak upper gradient \(a\) of a weak \(K\)-parametrization \(H\), then \(a>0\) almost everywhere.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:homeo}, \(H\) is a homeomorphism. Suppose \(E=\{a=0\}\) has positive area and choose disjoint discs \(U_j\) avoiding \(0,1,\infty\), each meeting \(E\) in positive area (take successively smaller neighborhoods of distinct density points converging to a density point). Fix \(0<k_j\uparrow1\). Recursively choose positive-area subsets \(E_j\subset E\cap U_j\); let \(\psi_n\) solve the Beltrami equation with coefficient \(\sum_{j\le n} k_j\mathbf{1}_{E_j}\), fixing the three marked points. We can make the uniform distances of \(\psi_n,\psi_n^{-1}\) from their predecessors each less than \(2^{-n}\). Indeed at stage \(n\) all such maps have a common finite distortion bound. Shrink the added set in measure; normalized compactness gives limits for maps and inverses. On compact coordinate charts the derivatives have bounded \(L^2\)-norm by distortion and bounded image area, so the newly added term tends to zero distributionally by Cauchy--Schwarz. The old coefficient times the weak derivatives passes to the limit. Normalized uniqueness gives precisely the previous solution, establishing the choice.

The resulting limit \(\psi\) is a homeomorphism, but not quasiconformal: on \(\psi_j(U_j)\) the maps \(\psi_n\psi_j^{-1}\) for \(n\ge j\) are conformal and their homeomorphic limit is conformal. Thus the distortion on each \(E_j\) equals \((1+k_j)/(1-k_j)\) a.e. Yet \(H\psi_n^{-1}\) has a weak upper gradient \((a\circ\psi_n^{-1})\|D\psi_n^{-1}\|\). Quasiconformal changes preserve zero-modulus families and are absolutely continuous on modulus-almost every curve. Outside the distorted patches the squared derivative norm equals the inverse Jacobian; on them the factor \(a\) is zero. Change of variables preserves the pushed-forward energy bound. The weak compactness argument of the preceding section applies to the uniform limit \(H\psi^{-1}\), which remains weak \(K\). Since \(H\) is a homeomorphism, the unique transition would be \(\psi^{-1}\), contradicting essential uniqueness.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Assume condition (2), which is equivalent to condition (3). Consider two parametrizations \(H_i\) of weak constants \(K_i\). In planar coordinates, Sobolev Lipschitz decomposition and metric differentiation give seminorms \(p_i\) almost everywhere on countably many Lipschitz pieces. By the metric area formula their degenerate parts have image area zero and hence zero upper gradient almost everywhere there by the pushed-forward energy bound. Positivity excludes these parts up to a source null set. For the resulting norm put \(M_0=\max_{|u|=1}p_i(u),\ m_0=\min_{|u|=1}p_i(u)\), and \(B_0=\{p_i\le1\}\). The weak upper gradient bounds \(M_0\) almost everywhere (test almost every line in countably many directions); the normalized metric Jacobian is \(\pi/|B_0|\). Injectivity and the energy bound imply \(M_0^2|B_0|/\pi\le K_i\). The centrally symmetric convex body \(M_0 B_0\) contains the unit disk and a pair of opposite extremal points at Euclidean distance \(M_0/m_0\) from the origin. Split it into halves by the diameter perpendicular to these extrema and write the extremal points as \(p_\pm=\pm(M_0/m_0)e_1\), after rotation. Apply the map \(x\mapsto(m_0/M_0)p_\pm+(1-m_0/M_0)x\) to the corresponding half. Its first coordinate has absolute value \(1+(1-m_0/M_0)|x_1|\ge1\). Both images thus lie in the body outside the open unit disk, in opposite half-planes, and their combined area is the original body area times \((1-m_0/M_0)^2\). This also holds in the degenerate ratio-zero case. Consequently
\[
  (1-m_0/M_0)^2\le 1-\pi/(M_0^2|B_0|)\le 1-1/K_i,
  \qquad M_0/m_0\le R(K_i):=K_i+\sqrt{K_i(K_i-1)}.
\]
If \(H_2=H_1\theta\), essential uniqueness supplies a quasiconformal \(\theta\). At almost every common density point of the pieces, \(p_2(z)=p_1(\theta z)\circ D\theta(z)\); preimages of exceptional null sets are null. Comparing singular values therefore bounds the plane quasiconformal distortion of \(\theta\) by \(R(K_1)R(K_2)\), independently of the chosen quadrilateral.

Apply Theorem~\ref{thm:detect} separately to the two conjugate directions \(\Gamma,\Gamma^*\) in \(Q\) with common \(K=K_*(1+\tau)\). The two source families become conjugate crossings of the same round-sphere quadrilateral after one change of parameter; conjugate moduli there have product one. Hence
\[
  \Mod_X\Gamma\ \Mod_X\Gamma^*
   \le (K_*/\tau)^2 R(K)^2 .
\]
This holds for every \(Q\), so the product criterion \cite[Theorem 5.10]{survey} gives reciprocity. This finishes the proof.
\end{proof}

\section*{Declaration of AI assistance}
OpenAI's ChatGPT and Codex were used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}